\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Proposition D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\lean}[1]{{\ttfamily\begingroup\def\_{\textunderscore\allowbreak}#1\endgroup}}

\title[Opposite-parity amicable pairs]{Amicable pairs of opposite parity with a bounded number of distinct prime factors}
\hypersetup{pdftitle={Amicable pairs of opposite parity with a bounded number of distinct prime factors}}
\author{David R. Jones}
\email{davidrjones77@gmail.com}
\date{December 2026}
\subjclass[2020]{Primary 11A25; Secondary 11G50, 11J97, 14G05, 68V20}
\keywords{amicable numbers, sum of divisors, opposite parity, Vojta's conjecture, heights, Lean}

\begin{document}

\begin{abstract}
Fix $K$. There are only finitely many amicable pairs $(m,n)$ with $m$ odd, $n$ even and at most $K$ distinct
primes dividing $mn$. There is no restriction on the exponents. More generally, for each $\varepsilon>0$ there
are $B$ and $\eta>0$ depending only on $K$ and $\varepsilon$ such that, whenever
$\sigma(m)=\sigma(n)=m+n$ and $\omega(mn)\le K$, every prime $q$ with $\ell=v_q(n)>B$
and $q^\ell\ge(m+n)^\varepsilon$ satisfies $q^{v_q(m)}\ge(m+n)^\eta$.
Under the same bound on $\omega(mn)$, pairs with $v_2(m)<v_2(n)$ satisfy
$m+n\le 2^{C v_2(m)}$ outside a finite set, for some $C=C(K)$.
The proof combines an explicit estimate for $2^{v_2(n)}$, an obstruction to polynomial curves and
OpenAI's truncated Vojta inequality. The main results are formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

Positive integers $m\neq n$ form an \emph{amicable pair} if each is the sum of the proper divisors of the other, that is,
\begin{equation}\label{eq:pair}
  \sigma(m)=\sigma(n)=m+n,
\end{equation}
where $\sigma$ is the sum-of-divisors function. As of December 2026 no amicable pair of opposite parity is known.

Write $\omega(x)$ for the number of distinct primes dividing $x$ and $v_p(x)$ for the exponent of $p$ in $x$.
We take $\N=\{0,1,\ldots\}$. The bound $K$, exponents, valuation thresholds and multiplicity bounds are in $\N$.
Dickson \cite{Dic13} proved that there are only finitely many odd perfect numbers with a given number of
distinct prime factors. For amicable pairs Borho \cite[p.~301, remark on Satz~6(b)]{Bor74b} suggested that
the analogue might fail, in view of Thabit's rule and its generalizations \cite{Bor72}. At bounded $\omega(mn)$
he announced four sufficient conditions for finiteness, deferring the proofs: coprimality, opposite parity with
bounded $2$-part of $mn$, bounded prime exponents in one member, or a bound $v_p(\gcd(m,n))<\mu$
for every prime $p$, with $\mu\ge2$ fixed.
In \cite[Korollar~4.4 and Satz~5.3]{Bor74a} he proved finiteness for opposite-parity pairs with the $2$-part
of $mn$ fixed and for pairs with two prescribed unequal $2$-adic valuations, respectively. His separate prime
counts admit only finitely many choices when $\omega(mn)\le K$.
Artjuhov \cite[Theorem~I]{Art75} proved finiteness when $\omega(mn)$ and the part of
$\operatorname{lcm}(m,n)$ supported on the common primes are both bounded. This includes the coprime case.
Pollack \cite{Pol15} made the coprime case explicit, and Suzuki \cite{Suz18} improved the bound.

Our main result removes the condition on the power of $2$.

\begin{mainA}
For every $K$ there are only finitely many pairs of positive integers $(m,n)$ with $m$ odd, $n$ even, $\omega(mn)\le K$
and $\sigma(m)=\sigma(n)=m+n$.
\end{mainA}

The proof gives no effective bound for $m+n$ in terms of $K$ alone. It rests on a uniform statement
without a parity restriction. Here and below $S=m+n$.

\begin{mainB}
For every $K$ and $\varepsilon>0$ there exist $B\in\N$ and $\eta>0$ with the following property. Let $m,n\ge1$ satisfy
$\sigma(m)=\sigma(n)=S$ and $\omega(mn)\le K$, and let $q$ be a prime with
\[
  v_q(n)>B\qquad\text{and}\qquad q^{v_q(n)}\ge S^{\varepsilon}.
\]
Then $q^{v_q(m)}\ge S^{\eta}$.
\end{mainB}

The order cutoff will give $\log q=o(\log S)$ along a sequence of counterexamples, while the power inequality
gives a lower bound for $v_q(n)\log q$. Borho \cite[\S3]{Bor74a} and Pollack
\cite[Theorem~8 and Proposition~9]{Pol12} show that in any infinite family of distinct amicable pairs with
bounded $\omega(mn)$ there is a fixed prime whose every power divides the gcd of some pair in the family.
In Theorem~B the constants are uniform for all qualifying primes, so $q$ can be prescribed separately for each pair.

The link between Theorems A and B is an elementary estimate.

\begin{mainD}
Let $m,n\ge1$ satisfy $\sigma(m)=\sigma(n)=S$, $\omega(mn)\le K$ and $v_2(m)<v_2(n)$. Then
\[
  S<2^{(v_2(n)+1)(6K)^{3K+1}}.
\]
\end{mainD}

For opposite parity $v_2(m)=0<v_2(n)$. Proposition~D makes $2^{v_2(n)}$ at least a fixed positive power of $S$.
Outside a finite set Theorem~B then gives $1=2^{v_2(m)}\ge S^\eta$, a contradiction. If the smaller
valuation is positive, the same estimate instead gives an upper bound for $S$ in terms of that valuation.

\begin{mainC}
For every $K$ there is $C\in\N$ such that all but finitely many pairs of positive integers with $\sigma(m)=\sigma(n)=S$, $\omega(mn)\le K$ and
$v_2(m)<v_2(n)$ satisfy $S\le 2^{C v_2(m)}$. Consequently:
\begin{enumerate}
  \item for each $a$ there are only finitely many such pairs with $v_2(m)=a$, while $v_2(n)$ is unrestricted;
  \item there is $M$ such that all but finitely many such pairs have fewer than $M$ odd prime factors of $mn$, counted
  with multiplicity.
\end{enumerate}
\end{mainC}

Part (1) extends \cite[Satz~5.3]{Bor74a}, where both powers of $2$ are prescribed.
When $1\le v_2(m)<v_2(n)$, both valuations and the odd primes may vary. Finiteness in this case
remains open (Section~\ref{sec:open}).

\paragraph{Earlier work.} We are unaware of an earlier proof of Theorem~A or Theorem~B. We make no claim of priority.
At bounded $\omega(m)+\omega(n)$, Yu \cite{Yu26a} gives an explicit bound when each member has bounded
exponents except at its largest prime factor. In \cite{Yu26b} it suffices to bound
$\min(v_p(m),v_p(n))$ at each shared prime $p$ unless $p$ is largest in both members.
The rational approximations in both papers use the factor $1-1/p$ and separation from $1$ by a denominator
bound. Proposition~D uses these ingredients to bound $S$ in terms of $K$ and the larger $2$-adic valuation.
Borho's limiting argument \cite[\S3]{Bor74a} is a qualitative antecedent.
For earlier formalizations of amicable numbers see \cite{KA20,CTZ26}.

\subsection*{Method}
Suppose Theorem~B fails. We choose a sequence of triples $(m,n,q)$ in which $\ell=v_q(n)$ tends to infinity.
After extraction, in each slot for a prime other than $q$ the prime and its two exponents are each constant
or tend to infinity. Rational coordinates including $x=q^{\ell+1}$ record the triples as points on an affine
variety $W$ over $\Q$. Every proper closed subset meets this family in only finitely many points.
We have $|x|_q\le S^{-\varepsilon}$, while the other coordinates have $q$-adic absolute value at most
$S^{o(1)}$. The primes at which any coordinate fails to be integral or $x$ fails to be a unit have product $S^{o(1)}$.

Take a smooth projective model of $W$ with boundary $D$ at infinity and let $E$ consist of the further components on
which $x$ vanishes. The truncated Vojta inequality for $D+E$, proved by OpenAI \cite{OAI26}, counts primes of
contact with $D+E$ only once, so the proximity of the points to $E$ at $q$ forces the height for $K_V+D$ to be
eventually at most $-cL$, where $L=\log S$. For each integer $a\ge0$, the section theorem
(Theorem~\ref{thm:section}) gives a nonzero section of some positive power of
$(K_V+D)^{\otimes a}\otimes H$ for a fixed big $H$, provided no nonconstant polynomial curve passes
through the generic point of $W$. For large $a$ this contradicts the height estimate.
To exclude such a curve we take the residue at infinity of the identity for $m/\sigma(m)+n/\sigma(n)$.
The resulting identity fails by monotonicity or by comparison of $q$-adic valuations (Proposition~\ref{prop:rigid}).

\subsection*{Formalization}
The Lean~4 proofs of Theorems A--C and Proposition~D are described in Section~\ref{sec:lean}.
The geometric argument uses OpenAI's Lean proofs \cite{OAI26lean} of the truncated Vojta inequality,
the properties of Weil heights and a counting estimate. We adapt OpenAI's arc argument for the section theorem.

\section{Size estimates}\label{sec:size}

Throughout, $g(x)=x/\sigma(x)$. Since $\sigma$ is multiplicative, $g$ is multiplicative, and for a prime power
\begin{equation}\label{eq:gpp}
  g(p^v)=\frac{1-1/p}{1-p^{-v-1}},\qquad 1-\frac1p\le g(p^v)\le 1 .
\end{equation}
A pair with $\sigma(m)=\sigma(n)=S=m+n$ satisfies
\begin{equation}\label{eq:balance}
  g(m)+g(n)=1 .
\end{equation}
If $d$ is a unitary divisor of $m$, meaning $\gcd(d,m/d)=1$, then $\sigma(d)\mid\sigma(m)=S$. We use this repeatedly.

\begin{proof}[Proof of Proposition~D]
Put $a=v_2(m)<b=v_2(n)$, so $b\ge1$, $2\mid mn$ and $K\ge1$. Since $a<b$ we have $v_2(S)=v_2(m+n)=a$. Suppose
$S\ge 2^{(b+1)(6K)^{3K+1}}$.

\emph{Choice of scale.} Put $A_j=2^{(b+1)(6K)^j}$ for $0\le j\le 3K+1$.
For $0\le j\le 3K$, $A_{j+1}=A_j^{6K}$, so the intervals $[A_j,A_{j+1})$ are disjoint.
Call a \emph{point} any prime dividing $mn$ or any prime power $p^{v_p(m)}>1$ or
$p^{v_p(n)}>1$. There are at most $K+2K=3K$ points, so some interval $[A,A^{6K})$ with $A=A_j$ contains none. Note
$A\ge 2^{b+1}\ge4$ and $S\ge A^{6K}$.

\emph{Truncation.} For $x\in\{m,n\}$ every prime $p\mid x$ falls in one of three classes: $p^{v_p(x)}<A$ (a
\emph{small block}); $p<A$ and $p^{v_p(x)}\ge A^{6K}$ (a \emph{large power of a small prime}); or $p\ge A^{6K}$ (a
\emph{large prime}). Let $c_x$ be the product of the small blocks of $x$, let $M_x$ be the set of small primes with large
powers in $x$, and put
\[
  T_x=g(c_x)\prod_{p\in M_x}\Bigl(1-\frac1p\Bigr).
\]
The $2$-blocks $2^a$ and $2^b$ are below $A$, so $2\notin M_m\cup M_n$ and the $2$-parts of $m$ and $n$ divide
$c_m$ and $c_n$.

\emph{The truncations sum to $1$.} Let $\delta=A^{-6K}$. By \eqref{eq:gpp}, for $p\in M_x$ the factor $g(p^{v})$ lies
between $1-1/p$ and $(1-1/p)(1-\delta)^{-1}$, and for a large prime it lies between $1-\delta$ and $1$. At most $K$ such
factors occur in $x$, so $(1-\delta)^K T_x\le g(x)\le(1-\delta)^{-K}T_x$.
Since $T_x\le1$, $(1-\delta)^K\ge1-K\delta$ and $K\delta\le1/4$, each error is at most
$K\delta/(1-K\delta)\le2K\delta$. In particular,
\[
  |T_m+T_n-1|=|T_m+T_n-g(m)-g(n)|\le 8K\delta .
\]
The denominator of $T_x$ divides $\sigma(c_x)\prod_{p\in M_x}p$.
We have $\sigma(c)\le 2^{\omega(c)}c$ also for $c=1$. The blocks in $c_x$ and the primes in $M_x$
are all below $A$ and use disjoint sets of primes. Thus the denominator is at most
$2^K A^{\omega(x)}\le 2^KA^K$. If
$T_m+T_n\neq1$ then $|T_m+T_n-1|\ge 4^{-K}A^{-2K}$, contradicting $8K\delta<4^{-K}A^{-2K}$, which holds because
$A^{4K}\ge 4^{4K}>8K\cdot4^{K}$. Hence $T_m+T_n=1$.

\emph{No large powers of small primes.} Since $c_x$ is a unitary divisor of $x$, $\sigma(c_x)\mid S$ and
$v_2(\sigma(c_x))\le a$. Thus $v_2(T_n)\ge b-a\ge1$. Also $v_2(T_m)\ge a-a=0$, with strict inequality if $M_m$ is
nonempty, because each $p\in M_m$ is odd and contributes the even factor $p-1$. As $v_2(T_m+T_n)=0$, we get $v_2(T_m)=0$ and
$M_m=\emptyset$. Suppose $M_n\neq\emptyset$ and let $P$ be its largest element, an odd prime. Then $P\nmid c_n$, $P$
divides none of the numbers $p-1$ with $p\in M_n$, and so $v_P(T_n)<0$. Hence $v_P(T_m)=v_P(T_n)<0$; as $M_m$ is empty,
$T_m=c_m/\sigma(c_m)$ and $v_P(\sigma(c_m))>v_P(c_m)=v_P(m)$, the last because $P$ has no large power in $m$. But
$P^{v_P(n)}\ge A^{6K}>P^{v_P(m)}$, so $v_P(S)=v_P(m+n)=v_P(m)$, contradicting $\sigma(c_m)\mid S$. So
$M_n=\emptyset$.

\emph{Conclusion.} Now $T_x=g(c_x)$, and $g(x)=g(c_x)\prod g(p^{v_p(x)})$ over the large primes of $x$, each factor
less than $1$. By \eqref{eq:balance} and $T_m+T_n=1$ there are no large primes.
Both members exceed $1$ since $\sigma(1)=1<S$. Thus $x=c_x<A^{\omega(x)}$ and
$S<2A^K<A^{6K}$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:floor}
Let $m,n\ge1$ satisfy $\sigma(m)=\sigma(n)=S$ and $v_2(m)<v_2(n)$. Every odd prime $p$ dividing $mn$ satisfies
$p>2^{v_2(m)}$.
\end{lemma}

\begin{proof}
Let $a=v_2(m)$ and $A=2^a$. For $a\le1$ this holds since $p\ge3$. Let $a\ge2$, so $A\ge4$. The function
$c\mapsto g(2^c)=2^c/(2^{c+1}-1)$ is decreasing. By \eqref{eq:gpp}, $g(p^e)\le g(p)=p/(p+1)$ for $e\ge1$.
If $p\mid m$, multiplicativity gives $g(m)\le g(2^a)p/(p+1)$ and $g(n)\le g(2^{a+1})$, so
\eqref{eq:balance} gives
\[
  1\le\frac{A}{2A-1}\cdot\frac{p}{p+1}+\frac{2A}{4A-1},
\]
which rearranges to $p(3A-1)\ge(2A-1)^2$; since $(2A-1)^2>A(3A-1)$ for $A\ge3$, we get $p>A$. If $p\mid n$, then
$g(m)\le g(2^a)$ and $g(n)\le g(2^{a+1})p/(p+1)$, giving $p(3A-1)\ge(A-1)(4A-1)$, and $(A-1)(4A-1)>A(3A-1)$ for $A\ge4$.
\end{proof}

\begin{lemma}\label{lem:oddcount}
Let $m,n\ge1$ satisfy $\sigma(m)=\sigma(n)=S$ and $v_2(m)<v_2(n)$, and suppose $S\le 2^{Cv_2(m)}$ for $C\in\N$. Then the number of odd
prime factors of $mn$, counted with multiplicity, is less than $2C-2$.
\end{lemma}

\begin{proof}
Let $a=v_2(m)$ and $A=2^a$. The hypothesis forces $a\ge1$, so $A\ge2$. Let $\Omega$ be the odd multiplicity in question.
By Lemma~\ref{lem:floor} each odd prime factor exceeds $A$, and $2^{v_2(n)}\ge2A$, so $mn>A^{\Omega+2}$. On the other
hand $mn<S^2\le A^{2C}$. Hence $\Omega+2<2C$.
\end{proof}

\section{Geometric input}\label{sec:geom}

\subsection*{The section theorem}
Let $k$ be a field of characteristic zero and $V$ a smooth projective integral variety over $k$ with a reduced divisor
$D$ with simple normal crossings. Let $x_0=1,x_1,\dots,x_N\in k(V)$. We say that the tuple is an \emph{infinity chart}
for $D$ if every point $v\in V$ has an index $p$ such that each $x_i/x_p$ is regular at $v$ and $1/x_p$ is regular at
$v$ and vanishes near $v$ exactly on $D$. For example, suppose $V$ maps birationally by a morphism
to the projective closure of the affine variety with coordinates $x_1,\ldots,x_N$, and $D$ is the
reduced inverse image of the hyperplane at infinity. At $v$ take $p$ with the corresponding homogeneous
coordinate nonzero at the image of $v$.

\begin{definition}\label{def:rigid}
A tuple $(x_i)$ in a field $F\supseteq k$ is \emph{affinely rigid} over $k$ if for every algebraically closed field
$K'\supseteq F$ and every $k$-algebra homomorphism $\varphi\colon F\to K'(T)$ with $\varphi(x_i)=P_i\in K'[T]$ and
$P_i(0)=x_i$ for all $i$, every $P_i$ is constant.
\end{definition}

When the $x_i$ generate $F$ over $k$, this says that no nonconstant polynomial curve passes through
the generic point of the affine variety with coordinate ring $k[x_i]$. Indeed, evaluation at $T=0$
makes the induced map on this ring injective, so it extends to the fraction field.

\begin{theorem}[Section theorem]\label{thm:section}
Let $V$, $D$ be as above, $H$ a big line bundle on $V$, and $(x_i)$ an infinity chart for $D$ that generates $k(V)$ over
$k$ and is affinely rigid over $k$. Then for every $a\ge0$ some positive power of $(K_V+D)^{\otimes a}\otimes H$ has a
nonzero global section.
\end{theorem}

Here $K_V+D$ is the log canonical bundle. Since $H$ is big, the conclusion for all $a$ is equivalent to
pseudoeffectivity of $K_V+D$.

\begin{remark}
Over $\C$ there is another proof. If $K_V+D$ is not pseudoeffective, Boucksom, Demailly, P\u{a}un and
Peternell \cite[Theorem~0.2]{BDPP13} give a covering family of curves of negative $(K_V+D)$-degree.
On a general member $C$ not contained in $D$, Chen and Tseng \cite[Theorem~1.1]{CT26} give a dense
open subset of $C\setminus D$ through each point of which passes a rational curve meeting $D$ in at
most one point on its normalization. Work on the open where the chart is an isomorphism onto an open of
the affine image. Through a point of this open the curve cannot be contracted. Deleting the point over
$D$, or another point away from the chosen lift if the curve misses $D$, gives a nonconstant polynomial map
from $\A^1$ to the affine image.

For each degree bound the coefficients of these nonconstant maps are parametrized by a variety of
finite type, by imposing the equations of the image and excluding constant maps. Consider evaluation at
zero, translating the parameter to put the chosen lift there. If no evaluation map dominates, the closures
of their images form a countable collection of proper closed subsets. Over $\C$ we can choose a very
general member $C$ of the covering family contained in none of their inverse images on the isomorphism
open. Each then accounts for only finitely many points of $C$, which cannot cover a nonempty open of $C$.
Thus some evaluation map dominates. A point of its generic fiber over an algebraic closure of the function
field contradicts Definition~\ref{def:rigid}. For surfaces compare Keel and McKernan \cite{KM99}.
\end{remark}

The Lean proof of Theorem~\ref{thm:section} adapts the arc argument
\cite{OAI26lean} in \lean{Vojta/\allowbreak Geometry/\allowbreak Arc} and
\lean{DenseOpen/\allowbreak ArcCriterion.lean}. We outline the changes implemented in our modules
\lean{ArcSections}, \lean{UntwistedChart} and \lean{LogCanonicalSections}.
\begin{enumerate}
  \item OpenAI's arc criterion uses a \emph{barrier} for arcs through the generic point.
  For some integer $L>0$ and every truncation order $N$, suppose the homogeneous coordinate
  series, scaled by a common series with constant term $1$, have zero coefficients in all
  degrees $N/L<j\le N$. Then either the truncations are constant or those indexed by the
  boundary have a common root. In the primitive case the latter is excluded.
  We use twist zero and the empty tensor, so the denominator is $1$. The lifting argument
  in \texttt{HigherCoefficients} then gives a function-field map, and affine rigidity forces constancy.
  \item The barrier feeds the upstream arc tests and determinant estimate with the same height budget as
  \texttt{Effectivity}. We triangularize the whole logarithmic tangent frame over each good valuation ring. This gives,
  for each $a$, an $m>0$ and a nonzero $c$ with $(h_v\det_p(e_v)^a)^m c$ integral at every good place $v$, where $e_v$
  are local frames, $p$ a fixed rational tangent basis and $h_v$ local coefficients of $H$.
  \item At the divisorial places of $V$ the infinity chart gives integrality: in a log chart with parameters $z_i$ for
$D$, the local equation $1/x_p$ is a unit times a monomial in the $z_i$, so its logarithmic differential
is regular as a section of $\Omega^1_V(\log D)$. The
  upstream local formula for log canonical generators in logarithmic frames and the discrete valuation ring criterion
  then give a global section of a power of $(K_V+D)^{\otimes a}\otimes H$.
\end{enumerate}

\subsection*{Heights}
For a nonzero rational number $y=u/v$ in lowest terms let $h(y)=\log\max(|u|,|v|)$, and for a prime $w$ let
$|\cdot|_w$ be the $w$-adic absolute value with $|w|_w=1/w$. On a smooth projective variety $V$ over $\Q$ we use Weil
heights $h_\mathcal L$ for line bundles $\mathcal L$, defined up to bounded functions, additive in $\mathcal L$ up to
bounded error, and bounded below outside the base locus of $\mathcal L$. For a reduced divisor $\Delta$ with simple
normal crossings and $P\in V(\Q)$ not in $\Delta$, the truncated counting function $N^{(1)}(\Delta,P)$ is the sum of
$\log w$ over the primes $w$ at which the reduction of $P$ meets the reduction of $\Delta$ on a fixed
proper integral model outside a finite set of primes. Changing the model or the finite set changes the
sum by a bounded amount.

\begin{theorem}[OpenAI {\cite[Theorem~A]{OAI26}}, degree one]\label{thm:vojta}
Let $V$ be smooth, projective and integral over $\Q$, $\Delta$ a reduced divisor with simple normal crossings, $H$ a big
line bundle and $\epsilon>0$. There is a proper closed subset $Z\subset V$ containing $\Delta$ such that for all $P\in V(\Q)\setminus Z$,
\[
  h_{K_V+\Delta}(P)\le N^{(1)}(\Delta,P)+\epsilon\,h_H(P)+O_\epsilon(1).
\]
\end{theorem}

This is the rational-point case of Vojta's conjecture \cite{Voj87,Voj98}. In \cite[Theorem~A]{OAI26}
take the base field $\Q$ and degree bound $1$. The discriminant term vanishes. For a real $\epsilon>0$
one may use a smaller positive rational and the lower bound for $h_H$ outside a proper closed set,
enlarging $Z$ accordingly. We use the existential formulation proved in Lean in \cite{OAI26lean}.

\subsection*{The height proposition}
Let $W\subseteq\A^I_\Q$ be an integral closed subvariety, $I$ finite, with coordinate functions $x_c$, $c\in I$, all
nonzero in $\Q(W)$, one of them identically $1$, generating $\Q(W)$. Let $\mathcal P\subseteq W(\Q)$ be an infinite set
of points at which no coordinate vanishes, such that every proper closed subset of $W$ contains only finitely many
points of $\mathcal P$. Let $L\colon\mathcal P\to\R_{\ge0}$ with only finitely many $t$ satisfying $L(t)\le B$, for each
$B$. Fix a coordinate $x_\bullet$. ``For all but finitely many $t$'' is abbreviated ``eventually''.

\begin{proposition}\label{prop:height}
Suppose the tuple $(x_c)$ is affinely rigid over $\Q$, and that there are constants $C,\tau\ge1$, $c_1,c_2\ge0$, a prime
$w(t)$ and a positive integer $N(t)$ for each $t\in\mathcal P$ such that:
\begin{enumerate}
  \item[(a)] $h(x_c(t))\le C L(t)$ for all $c$ and $t$;
  \item[(b)] $-\log|x_\bullet(t)|_{w(t)}\ge L(t)/\tau$, and for each $\delta>0$, eventually
  $\log|x_c(t)|_{w(t)}\le\delta L(t)+c_1$ for all $c$;
  \item[(c)] for every prime $w$: if $|x_c(t)|_w>1$ for some $c$ then $w\mid N(t)$, and if $w\nmid N(t)$ then
  $|x_\bullet(t)|_w=1$; and for each $\delta>0$, eventually $\log N(t)\le\delta L(t)+c_2$.
\end{enumerate}
Then these hypotheses are contradictory.
\end{proposition}

\begin{proof}
\emph{Model.} Use the index $1$ for the constant coordinate. Embed $W$ in $\P^{|I|-1}$ by
$[x_c]_{c\in I}$ and take the closure of the graph of $x_\bullet$ in $\P^{|I|-1}\times\P^1$.
By resolution of singularities over $\Q$ (in Lean, OpenAI's resolution theorem), there is a smooth
projective integral $V$ with a projective birational morphism to this closure such that the reduced
preimage $D$ of $\{Z_1=0\}$ and the reduced union $E$ of components of $x_\bullet^*(0)$ not contained in
$D$ form a simple normal crossings divisor $D+E$. Here $x_\bullet$ also denotes the morphism to
the second factor. The first projection gives an infinity chart $x_c=Z_c/Z_1$ for $D$ generating
$\Q(V)$. This projection is birational onto its image, so its pullback $H$ of $\cO(1)$ is big.
Over a dense smooth open $U\subset W$ avoiding the zeros of $x_\bullet$ the map to the first
factor is an isomorphism onto $U$. Eventually $t\in U$, giving lifts $P_t\in V(\Q)$.
The image of a proper closed subset of $V$ is closed of dimension less than $\dim W$, so the lifts
eventually avoid each such subset.

\emph{Size.} Since one coordinate is $1$, the projective height is bounded by the sum of the
coordinate heights. Thus $h_H(P_t)\le C'L(t)+O(1)$ with $C'=C\,|I|$ by (a).

\emph{Counting.} Extend the morphisms and the inclusions defining the supports of $D$ and $E$
over $\Z[1/M]$ for some fixed $M$. For $w\nmid M$ normalize the homogeneous coordinates to be
$w$-integral with at least one unit. If the reduction meets $D$, then $Z_1$ reduces to zero, so
$|x_c(t)|_w>1$ for some $c$. If it meets $E$, the second projection reduces to zero, so
$|x_\bullet(t)|_w<1$. In either case $w\mid N(t)$ by (c). Counting each prime once gives
$N^{(1)}(D+E,P_t)\le\log N(t)+O(1)$, including the fixed contribution from primes dividing $M$.
This is eventually at most $\delta L(t)$ plus a constant for every $\delta>0$.

\emph{Proximity.} Fix model metrics and write $\lambda_{F,w}$ for the local height of a divisor $F$.
For the finitely many divisors and comparisons below, additivity and functoriality have errors bounded
by constants $c_w\ge0$ independent of the point. For the effective divisors used below we also have
$\lambda_{F,w}\ge-c_w$ off their supports. Indeed, after enlarging $M$, the identities and effective
divisor inequalities extend over $\Z[1/M]$, where model local heights of effective divisors are
nonnegative. At the remaining places, including infinity, the metric comparisons are bounded by
compactness. Thus we may take $c_w=0$ outside a fixed finite set and $\sum_w c_w<\infty$.

Put $F=x_\bullet^*(0)$ and $G=x_\bullet^*(\infty)$. Choose an integer $b\ge1$ with $F\le b(D+E)$.
Since $\lambda_{F,w}-\lambda_{G,w}=-\log|x_\bullet|_w+O(c_w)$ and $D$ is bounded above by the
full pullback of the hyperplane at infinity, we have
\[
\begin{aligned}
 b\lambda_{E,w}(P_t)&\ge -\log|x_\bullet(t)|_w-b\lambda_{D,w}(P_t)-O(c_w),\\
 \lambda_{D,w}(P_t)&\le\max_c\log|x_c(t)|_w+O(c_w).
\end{aligned}
\]
At $w=w(t)$ use (b) with $\delta=1/(4b\tau)$. Then
$b\lambda_{E,w(t)}(P_t)\ge 3L(t)/(4\tau)-O(1)$ uniformly in the chosen prime.
Eventually $\lambda_{E,w(t)}(P_t)\ge L(t)/(2b\tau)$. The other places together contribute
at least $-\sum_w c_w$, so $h_E(P_t)\ge L(t)/(2b\tau)-O(1)$.

\emph{Vojta.} Apply Theorem~\ref{thm:vojta} to $(V,D+E,H)$. Since $\cO(D+E)\cong\cO(D)\otimes\cO(E)$ and the points leave
the exceptional set,
\[
  h_{K_V+D}(P_t)=h_{K_V+D+E}(P_t)-h_E(P_t)+O(1)\le N^{(1)}(D+E,P_t)+\epsilon C'L(t)-\frac{L(t)}{2b\tau}+O_\epsilon(1).
\]
Choose $\epsilon C'\le1/(8b\tau)$ and use the counting estimate with $\delta=1/(8b\tau)$.
Absorbing the bounded terms gives $h_{K_V+D}(P_t)\le-\kappa L(t)$ eventually, with $\kappa=1/(8b\tau)$.

\emph{Sections.} Fix an integer $a>C'/\kappa$. By Theorem~\ref{thm:section}, some power $((K_V+D)^{\otimes a}\otimes
H)^{\otimes r}$ has a nonzero section $s$. Eventually $P_t$ avoids the zero locus of $s$, so the height of this bundle
at $P_t$ is bounded below. But it equals $r(a\,h_{K_V+D}(P_t)+h_H(P_t))+O(1)\le r(C'-a\kappa)L(t)+O(1)$, which tends
to $-\infty$.
\end{proof}

\section{Families of pairs and rigidity}\label{sec:families}

Fix $K$. Let $\mathcal T$ be the set of triples $(m,n,q)$ with $m,n\ge1$, $\sigma(m)=\sigma(n)=m+n$, $\omega(mn)\le K$, $q$
prime and $v_q(m)<v_q(n)$. Write $j=v_q(m)$, $\ell=v_q(n)$ and $S=m+n$. Since $j<\ell$, $v_q(S)=j$.

\subsection*{Extraction}
List the primes of $mn$ other than $q$ in increasing order as $p_1(t),\dots,p_r(t)$, with exponents
$e_i(t)=v_{p_i}(m)$ and $f_i(t)=v_{p_i}(n)$. Since $q\mid n$, $r\le K-1$.
From any infinite subset of $\mathcal T$ choose an infinite subset with constant $r$. For each
$p_i,e_i,f_i$ in turn, restrict to an infinite constant fiber if possible. Otherwise all fibers are
finite and we can successively choose points with distinct values. On the resulting infinite set
$\mathcal S$ each function is constant or injective. Call $i$ \emph{free} if $p_i$ is injective
and $e_i,f_i$ are constant.
Put $L=\log S$. Only finitely many triples have bounded $S$, since $q\mid n$.
If $p_i$ is injective at a non-free slot, some exponent $d_i\in\{e_i,f_i\}$ is injective.
It tends to infinity and, after omitting its possible zero, $\log p_i\le L/d_i$. Thus
\begin{equation}\label{eq:nonfree}
  \log p_i(t)=o(L(t))\qquad\text{for every non-free slot }i,
\end{equation}
where $o(L)$ for a nonnegative function means that for each $\delta>0$ the function is eventually
at most $\delta L+O(1)$. Here and below we exclude only finitely many points for each $\delta$.

\subsection*{Coordinates}
On $\mathcal S$ we use the following rational coordinates, each a function of $t$:
\begin{itemize}
  \item $1$, and the marked coordinate $x=q^{\ell+1}$, without an inverse;
  \item $q,\ q-1,\ q^{j+1}$ and their inverses;
  \item for each free slot, $p_i$, without an inverse;
  \item for each non-free slot, $p_i,\ p_i-1,\ p_i^{e_i+1},\ p_i^{f_i+1}$ and their inverses.
\end{itemize}
Coordinates accompanied by their inverses are called \emph{torus coordinates}. The tuple determines
the triple. It gives $q$, both marked powers and every other prime. The powers at a non-free slot
recover its exponents, and at a free slot these are already fixed.
By Noetherianity choose an infinite subset whose affine Zariski closure $W$ over $\Q$ is minimal.
No proper closed subset of $W$ contains infinitely many chosen points, by minimality. This also gives
irreducibility, since otherwise one of the finitely many components would contain infinitely many.
The coordinates generate $\Q(W)$.

Write $m=q^j u\prod_{i\text{ free}}p_i^{e_i}$ and $n=q^\ell v\prod_{i\text{ free}}p_i^{f_i}$, where $u$ and $v$ collect
the non-free blocks. For a block $p^e$ at a non-free slot, $p^e=p^{e+1}/p$ and $\sigma(p^e)=(p^{e+1}-1)/(p-1)$, and also
$q^j=q^{j+1}/q$ and $\sigma(q^j)=(q^{j+1}-1)/(q-1)$. So the four quantities
\[
  U=q^ju,\quad \sigma(U),\quad v,\quad \sigma(v)
\]
are polynomials in the torus coordinates and their inverses, and they define regular functions on $W$ with these values
at the points; we keep the names. Also $q^\ell=x/q$ and $\sigma(q^\ell)=(x-1)/(q-1)$. Writing
$s_e(y)=1+y+\dots+y^e$, \eqref{eq:balance} reads
\begin{equation}\label{eq:generic}
  \frac{U}{\sigma(U)}\prod_{i\text{ free}}\frac{p_i^{e_i}}{s_{e_i}(p_i)}
  +\frac{(q-1)x}{q(x-1)}\cdot\frac{v}{\sigma(v)}\prod_{i\text{ free}}\frac{p_i^{f_i}}{s_{f_i}(p_i)}=1 .
\end{equation}
All denominators are nonzero at the chosen points. Clearing them gives a polynomial identity on a
dense set, hence on $W$ and in $\Q(W)$.

\begin{proposition}\label{prop:rigid}
The coordinate tuple is affinely rigid over $\Q$.
\end{proposition}

\begin{proof}
Let $\varphi\colon\Q(W)\to K'(T)$ be as in Definition~\ref{def:rigid}, sending each coordinate $y$ to a polynomial $P_y$
with $P_y(0)=y$. For a torus coordinate $y$ we have $P_yP_{1/y}=1$, so $P_y$ is constant. Hence $\varphi(q)$,
$\varphi(U)$, $\varphi(\sigma(U))$, $\varphi(v)$ and $\varphi(\sigma(v))$ are constants. Only the free $p_i$ and $x$ can
move. Suppose some coordinate is nonconstant.

Apply $\varphi$ to \eqref{eq:generic} and evaluate at $T=\infty$, that is, apply the residue map of the valuation ring
of $K'(T)$ at infinity. Each displayed ratio lies in that ring, even when its numerator has a pole.
If $P_{p_i}$ moves, $P_{p_i}^e/s_e(P_{p_i})$ has numerator and denominator of the same degree and
leading coefficient. Its residue is $1$, also when $e=0$. If $P_x$ moves, $P_x/(P_x-1)$ has residue $1$.
Every constant polynomial equals its initial value. The remaining identity therefore lies in the image
of the given embedding $\Q(W)\hookrightarrow K'$. Pull it back by injectivity. Its remaining denominators
are nonzero at every chosen point, so we may specialize there.

If $x$ is fixed, some free $p_i$ moves, and the identity says $g(m')+g(n')=1$, where $m',n'$ are obtained from $m,n$ by
deleting the blocks of the moving free primes. Each deleted slot has a positive exponent in $m$ or $n$, and deleting a
block $p^e$ with $e\ge1$ strictly increases $g$. So $g(m')+g(n')>g(m)+g(n)=1$, a contradiction.

If $x$ moves, the identity says
\[
  g(A)+\frac{q-1}{q}\,g(B)=1,
\]
where $A$ is $m$ with the moving free blocks deleted and $B$ is $n$ with the block $q^\ell$ and the moving free blocks
deleted. Now $A$ is a unitary divisor of $m$, so $\sigma(A)\mid S$ and $v_q(\sigma(A))\le v_q(S)=j=v_q(A)$, giving
$v_q(g(A))\ge0$. And $q\nmid B$, so $v_q\bigl(\frac{q-1}{q}g(B)\bigr)\le-1$. A sum of a number with nonnegative
$q$-adic valuation and one with negative valuation cannot be $1$.
\end{proof}

\section{Proofs of the main theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~B]
Suppose the theorem fails for $K$ and $\varepsilon$. Then for each $k\ge1$ there are $m,n,q$ as in the theorem with
$\ell=v_q(n)>k$, $q^\ell\ge S^\varepsilon$ and $q^{j}<S^{\eta_k}$, where $j=v_q(m)$ and $\eta_k=\min(\varepsilon,1/k)$. If
$j\ge\ell$ then $q^j\ge q^\ell\ge S^\varepsilon\ge S^{\eta_k}$, so $j<\ell$ and the triple lies in $\mathcal T$. Since
$\ell>k$, infinitely many distinct triples arise. Removing a finite initial segment loses at most
finitely many triples, so on this set
\begin{equation}\label{eq:seq}
  \ell\log q\ge\varepsilon L,\qquad j\log q=o(L),\qquad \ell\to\infty .
\end{equation}
Also $\ell\log q\le L$, so $\log q\le L/\ell=o(L)$. Extract $\mathcal S$ and $W$ as in Section~\ref{sec:families}. We
check the hypotheses of Proposition~\ref{prop:height} with $x_\bullet=x=q^{\ell+1}$, $w(t)=q$ and
\[
  N(t)=q(q-1)\prod_{i\text{ non-free}}p_i(p_i-1).
\]
All coordinates are nonzero at the points. Rigidity is Proposition~\ref{prop:rigid}, and $L\to\infty$
by the finiteness of the set of triples with bounded $S$.

(a) Every coordinate is $N'$ or $1/N'$ with $1\le N'\le S^3$: for instance $p_i^{e_i+1}\le m\cdot mn\le S^3$ and
$q^{\ell+1}\le n\cdot S\le S^2$. So $h(x_c)\le3L$.

(b) $-\log|x|_q=(\ell+1)\log q\ge\varepsilon L$, so we may take $\tau=\max(1,1/\varepsilon)$. Every other coordinate
satisfies $|y|_q\le q^{j+1}\prod_{i\text{ non-free}}p_i$: integers have $|y|_q\le1$; $|1/q|_q=q$;
$|q^{-j-1}|_q=q^{j+1}$; $q-1$ and the powers of primes $p_i\neq q$ are $q$-adic units; and $|1/(p_i-1)|_q\le p_i-1$.
Let $J$ denote the set of non-free slots. By \eqref{eq:nonfree} and \eqref{eq:seq},
\[
  \log\Bigl(q^{j+1}\prod_{i\in J}p_i\Bigr)=(j+1)\log q+\sum_{i\in J}\log p_i=o(L).
\]

(c) If $|y|_w>1$ for a coordinate $y$, then $y=1/N'$ with $w\mid N'$, and every such $N'$ is a product of primes dividing
$q$, $q-1$, $p_i$ or $p_i-1$ for a non-free $i$; so $w\mid N(t)$. If $w\nmid N(t)$ then $w\neq q$ and
$|q^{\ell+1}|_w=1$. Finally $\log N(t)\le2\log q+2\sum_{i\in J}\log p_i=o(L)$.

Proposition~\ref{prop:height} now gives a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~A]
For both A and C put $D=(6K)^{3K+1}$ and $\varepsilon=1/(2(D+1))$.
If $b=v_2(n)>v_2(m)$, then $b\ge1$, and Proposition~D gives
$S<2^{(b+1)D}\le 2^{2b(D+1)}$, so $2^b\ge S^\varepsilon$.
In Theorem~A, $m$ is odd and $n$ is even. Let $B,\eta$ be given by
Theorem~B for $K$ and $\varepsilon$. Pairs with $b\le B$ have $S<2^{(B+1)D}$ and are finite in number. For the others,
Theorem~B with $q=2$ gives $1=2^{v_2(m)}\ge S^\eta>1$, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~C]
Let $a=v_2(m)<b=v_2(n)$. Take $D,\varepsilon,B,\eta$ as in the proof of Theorem~A.
Again $2^b\ge S^\varepsilon$ and pairs with $b\le B$ are finite in number.
For the others Theorem~B gives $2^a\ge S^\eta$, that is, $S\le 2^{Ca}$ for any integer
$C\ge1/\eta$. Part (1) follows since $S\le 2^{Ca}$ bounds $m$ and $n$ when $a$ is fixed, and part (2) follows from
Lemma~\ref{lem:oddcount} with $M=2C$.
\end{proof}

\section{Formalization}\label{sec:lean}

Lean~4 with Mathlib proves Theorems A--C and Proposition~D in the repository
\[\text{\url{https://github.com/davidrjones77/opposite-parity-amicable-bounded-omega}}.\]
All names in Table~\ref{tab:lean} are relative to the namespace \lean{AmicableBoundedOmega}.
The proofs of A, B and C discharge the geometric inputs in Lean. The table gives the role
of each declaration, including some intermediate results whose precise form differs from the text.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}
\toprule
Lean name & Content \\
\midrule
\lean{opposite\_parity\_amicable\_finite} & Theorem A (direct route) \\
\lean{MarkedPrimeChart.odd\_even\_finite} & Theorem A via Theorem B \\
\lean{MarkedPrimeChart.marked\_prime} & Theorem B \\
\lean{MarkedPrimeChart.unequal\_levels\_size} & Theorem C, size bound \\
\lean{MarkedPrimeChart.fixed\_smaller\_level\_finite} & Theorem C (1) \\
\lean{MarkedPrimeChart.unequal\_levels\_odd\_count} & Theorem C (2) \\
\lean{UnequalLevel.sum\_lt\_two\_pow} & Proposition D \\
\lean{TwoAdic.sum\_lt\_two\_pow} & Proposition D for opposite parity \\
\lean{MinLevel.two\_pow\_lt\_prime} & Lemma~\ref{lem:floor} \\
\lean{MinLevel.odd\_count\_add\_two\_lt} & Lemma~\ref{lem:oddcount} \\
\lean{ArcSection.qEff\_of\_rigid} & Theorem \ref{thm:section} \\
\lean{MarkedChart.false\_of\_hyps} & Proposition~\ref{prop:height} given the three geometric inputs below \\
\lean{MarkedPrimeChart.exists\_extracted} & Slot data used in Section~\ref{sec:families} \\
\lean{MarkedPrimeChart.affineRigid} & Proposition~\ref{prop:rigid} \\
\lean{MarkedPrimeChart.sizeHyp} & (a) with $C=3$ \\
\lean{MarkedPrimeChart.proxHyp} & (b) given the decay estimates \\
\lean{MarkedPrimeChart.countHyp} & (c) given the decay estimates \\
\bottomrule
\end{tabular}
\caption{Main statements of the formalization.}\label{tab:lean}
\end{table}

\subsection*{OpenAI's results}
The truncated Vojta inequality (Theorem~\ref{thm:vojta}), the properties of Weil heights and the estimate for truncated
counting functions enter as the Lean propositions \lean{ClosedPointTruncatedBound}, \lean{HeightSpec} and
\lean{CountSpec}, discharged by OpenAI's proofs \lean{closedPointTruncatedBound}, \lean{heightSpec} and
\lean{countSpec}. Their sources, 993 files of the OpenAI development at commit \texttt{0364b3e} \cite{OAI26lean}, are
included unchanged under the Apache License~2.0; they include OpenAI's resolution of singularities. The files adapted
for Theorem~\ref{thm:section} record their upstream origin.

\subsection*{Comparison with the paper}
The direct proof of A uses the chart with $q=2$ and parity in place of the valuation test in
Proposition~\ref{prop:rigid}. The second proof uses Theorem~B via C. For Proposition~D the Lean proof
uses total error $2(2^K-1)/A^{6K}$ and a denominator bound $A^{4K}$, yielding the same strict conclusion.

The extraction proof obtains the constant-or-injective dichotomy. The returned data retain moving
primes and fixed exponents on free slots and, elsewhere, a fixed prime or an injective exponent.
A separate step maximizes the common vanishing ideal of an infinite set of evaluations, the algebraic
counterpart of minimizing its closure. The proximity and counting declarations take the estimates
in \eqref{eq:seq} as input. The height argument bounds the errors at a varying place by finitely
supported functions of the place. It uses a smaller positive slope for the global height of $E$.

\subsection*{Reproducibility}
The repository pins Lean~4.34.1 and Mathlib at commit \texttt{d13f23b}, the versions used by the OpenAI development.
The README gives the build commands. The single import \lean{AmicableBoundedOmega} exposes all
declarations in Table~\ref{tab:lean}. Running \lean{lake env lean CheckAxioms.lean} prints their
axiom dependencies and those of the three geometric inputs and two intermediate results.

\section{Open problems}\label{sec:open}

\begin{question}
Are there only finitely many pairs with $\sigma(m)=\sigma(n)=m+n$, $\omega(mn)\le K$ and $1\le v_2(m)<v_2(n)$?
\end{question}

Write $a=v_2(m)$ and $b=v_2(n)$. Since $a\ge1$, the finite exceptions in Theorem~C can be absorbed
by increasing $C$ and $M$. Thus $S\le 2^{Ca}$ and the odd exponents follow finitely many patterns.
In a hypothetical infinite family $a$ tends to infinity, so by Lemma~\ref{lem:floor} every odd prime
dividing $mn$ tends to infinity. After extraction all odd slots are free.
Omit the inverse of $2^{a+1}$ from the chart of Section~\ref{sec:families}. The size bound (a)
is unchanged, (b) follows from Proposition~D since all remaining coordinates except $1/2$ are
integers, and (c) holds with $N=2$. The outstanding condition for this argument is rigidity,
since a polynomial curve can now vary $2^{a+1}$ without violating an inverse relation.

For example, let $m=2^a p_1p_2$ and $n=2^b p_3$, with $p_i$ odd primes and $p_1\ne p_2$.
Set $t=2^{a+1}$, $c=2^{b-a}$ and $P_i=p_i+1$. For a fixed gap $b-a$ the equalities
$\sigma(m)=\sigma(n)=m+n$ become
\[
 (t-1)P_1P_2=(ct-1)P_3,\qquad
 2(t-1)P_1P_2=t\bigl((P_1-1)(P_2-1)+c(P_3-1)\bigr).
\]
Since $ct-1\ne0$, eliminating $P_3$ gives
\[
  \bigl(2-(c+1)t\bigr)P_1P_2+t(ct-1)(P_1+P_2+c-1)=0.
\]
Over $\Q(t)$ the coefficients of $P_2$ and of $1$ in the left side are relatively prime
linear polynomials in $P_1$, so the generic fiber is irreducible.
For this fixed $c$ consider the component dominating the $t$-line, with
$P_3=(t-1)P_1P_2/(ct-1)$ at its generic point. Does a nonconstant polynomial curve through that
point exist on which $t,P_1,P_2$ and the recovered $P_3$ are all polynomials?
Equivalently one can work with both original equations in four coordinates, so that the curve may
pass through $ct=1$ if $P_3$ extends there. This example treats only one fixed gap.

\begin{question}
Can one compute bounds in Theorems A and B from their parameters? Proposition~D is explicit.
OpenAI's Theorem~A \cite{OAI26} computes an exceptional set and a constant for specified input
data, height presentations and rational tolerance. Our proof does not construct the generic subfamily
and its model effectively from the arithmetic parameters or give uniform bounds for the sections
and exceptional loci needed as the model varies.
\end{question}

\begin{question}
For $v_2(m)=v_2(n)$, including odd--odd pairs, Theorem~B still applies at any qualifying prime,
but C and D do not apply. Thabit's rule and its generalizations \cite{Bor72} suggest a difficulty.
Put $u=2^{r-1}$ for $r\ge2$ and write $p=3u-1$, $q=6u-1$, $s=18u^2-1$. The identity
\[
 (4u-1)(p+1)(q+1)=(4u-1)(s+1)=2u(pq+s)
\]
gives the divisor-sum equations for $2u\,pq$ and $2u\,s$ when $p,q,s$ are prime.
It gives a polynomial curve in the relaxed equations with coordinates $u,p,q,s$.
It proves neither infinitude of the prime specializations nor the existence of such a curve
when the chart includes $1/u$. Which equal-level families admit affinely rigid charts?
\end{question}

\section*{Acknowledgements}
The author directed the work and is responsible for its content. Claude (Anthropic) assisted with
the mathematics, Lean formalization and writing. Codex (OpenAI) assisted with the literature review,
proof audit and revision of the manuscript.

\end{document}